\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb,booktabs}
\usepackage[hidelinks]{hyperref}
\usepackage[margin=1.12in]{geometry}
\hypersetup{
  pdftitle={Grothendieck rings of near-near-group fusion categories},
  pdfauthor={Kai Wang},
  pdfsubject={Classification of the Grothendieck rings of near-near-group fusion categories},
  pdfkeywords={near-near-group fusion categories, near-group categories, Grothendieck rings, Tambara-Yamagami categories}
}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\numberwithin{equation}{section}
\newcommand{\C}{\mathcal C}
\newcommand{\D}{\mathcal D}
\newcommand{\E}{\mathcal E}
\newcommand{\T}{\mathcal T}
\newcommand{\PP}{\mathcal P}
\newcommand{\ZC}{\mathcal Z(\C)}
\newcommand{\one}{\mathbf 1}
\newcommand{\CC}{\mathbb C}
\newcommand{\ZZ}{\mathbb Z}
\DeclareMathOperator{\FPdim}{FPdim}
\DeclareMathOperator{\Irr}{Irr}
\DeclareMathOperator{\Rep}{Rep}
\DeclareMathOperator{\Fun}{Fun}
\DeclareMathOperator{\Vect}{Vec}
\DeclareMathOperator{\BrPic}{BrPic}
\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\End}{End}
\DeclareMathOperator{\rk}{rk}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}

\title[Grothendieck rings of near-near-group fusion categories]
  {Grothendieck rings of\\ near-near-group fusion categories}
\author{Kai Wang}
\author{Jingcheng Dong}
\author{Libin Li}
\dedicatory{%
  \begin{minipage}{0.92\textwidth}
  \centering\footnotesize\itshape
  \vspace{6pt}
  This paper builds on the classification of the Grothendieck rings
of near-Tambara--Yamagami fusion categories (\arxiv{2610.35574}).
    OpenAI's ChatGPT assisted with the research and writing.%
  \vspace{5pt}
  \end{minipage}}
\date{}

\begin{document}
\begin{abstract}
We study fusion categories containing a near-group
fusion subcategory \(\D\) with exactly one 
simple object outside \(\D\). We prove that \(\D\) must be a
Tambara--Yamagami category. By the known classification in the
near-Tambara--Yamagami case, there are exactly three Grothendieck
rings up to based-ring isomorphism, all of rank six.
\end{abstract}
\maketitle

\section{Introduction}

Let \(\D\) be a fusion subcategory of a complex fusion category \(\C\). We say that \(\D\) has \emph{corank one} if \(\rk(\C)=\rk(\D)+1\), where rank counts isomorphism classes of simple objects. Writing \(\rho\) for the unique simple object outside \(\D\), one has \(U\otimes\rho\simeq\FPdim(U)\rho\) for every simple \(U\) of \(\D\). In particular, \(\D\) is integral. Dong, Chen and Wang studied such inclusions and classified their Grothendieck rings in rank four \cite{DCW}. Dong and Schopieray developed the character theory of the corresponding near-integral fusion rings \cite{DS}.

We call \(\C\) a \emph{near-near-group fusion category} if it contains a near-group fusion subcategory \(\D\) of corank one. Fix such a \(\D\). By the definition of a near-group category \cite{Siehler}, \(\Irr(\D)=G\sqcup\{t\}\), where \(G=G(\D)\) is the group of invertible simple objects and \(t\) is noninvertible. The multiplication in \(K_0(\D)\) is determined by the group law and
\begin{equation}\label{eq:inner}
 gt=tg=t,\qquad t^2=\sum_{g\in G}g+mt,\qquad m\in\ZZ_{\ge0}.
\end{equation}
When \(m=0\), \(\D\) is a Tambara--Yamagami category \cite{TY}, so \(\C\) is a near-Tambara--Yamagami fusion category. Dong, Palcoux and Wang classified the Grothendieck rings in this case \cite{DPW}. We show that the condition \(m=0\) follows from the corank-one hypothesis.

\begin{theorem}\label{thm:main}
Let \(\C\) be a near-near-group fusion category over \(\CC\), and let \(\D\subset\C\) be a near-group fusion subcategory of corank one. Then \(m=0\) in \eqref{eq:inner}.
\end{theorem}

In any categorification, a fusion subring spanned by a subset of the distinguished basis determines a fusion subcategory. Thus for \(m>0\) no fusion ring obtained by adjoining one basis element to \(K_0(\D)\) is categorifiable, regardless of the multiplicity of \(\rho\) in \(\rho\otimes\rho\). The case in which \(\D\) has the fusion rules of \(\Rep(S_3)\) was proved in \cite[Lemma~6.1]{DCW}.

\begin{samepage}
\begin{corollary}\label{cor:rings}
Every near-near-group fusion category \(\C\) over \(\CC\) has rank six. Up to based-ring isomorphism, there are exactly three possibilities for \(K_0(\C)\). In each case \(G\simeq C_2\times C_2\), \(t^2=\sum_{g\in G}g\), and
\[
 g\rho=\rho g=\rho,\qquad t\rho=\rho t=2\rho,\qquad
 \rho^2=\sum_{g\in G}g+2t+\kappa\rho,\qquad \kappa\in\{0,2,7\}.
\]
Each of the three rings is categorifiable.
\end{corollary}
\begin{proof}
Theorem~\ref{thm:main} makes \(\D\) a Tambara--Yamagami category. The list and the realizations now follow from \cite[Theorem~1.2]{DPW}.
\end{proof}
\end{samepage}

The proof begins with the known restrictions on integral near-group categories. For \(m>0\), these leave a cyclic group and a family of extraspecial \(2\)-groups. In the cyclic case a higher-indicator bound forces a generator of \(G\) to occur in the forgetful image of a particular simple object of the Drinfeld center. In the integral case that object generates a Tannakian category. The resulting permutation action determines how this category maps to \(\D\). For extraspecial groups the integral obstruction follows from the same action, while in the irrational case the formal codegrees and the conjugacy classes of \(G\) suffice.

\section{The near-group subcategory and the induction of the unit}\label{sec:prelim}

Throughout the proof we assume \(m>0\). We use the same symbol for a simple object and its class in the Grothendieck ring, and write \([W:X]\) for the multiplicity of a simple object \(X\) in \(W\). For a finite group \(P\), write \(\widehat P=\Hom(P,\CC^\times)\). Put
\[
 n=|G|,\qquad \delta=\FPdim(t),\qquad d=\FPdim(\rho),\qquad
 N=\FPdim(\D),\qquad \Delta=\FPdim(\C).
\]
Both \(t\) and \(\rho\) are self-dual. For simple \(U,V\in\D\), rigidity gives \([U\rho:V]=[U^*V:\rho]=0\). Comparing dimensions therefore gives \(U\rho=\FPdim(U)\rho\), and similarly \(\rho U=\FPdim(U)\rho\). Frobenius reciprocity and \eqref{eq:inner} yield
\begin{align}
 \delta&\in\ZZ_{\ge2}, & n&=\delta(\delta-m), & N&=n+\delta^2, \label{eq:N}\\
 \rho^2&=\sum_{g\in G}g+\delta t+\kappa\rho, &
 d^2&=N+\kappa d, & \Delta&=N+d^2, \label{eq:d}
\end{align}
where \(\kappa=[\rho^2:\rho]\). In particular \(0<m< n\), since \(1\le\delta-m\) and \(m<\delta\le n\).

\begin{lemma}\label{lem:types}
The possible parameters of \(\D\) belong to the following two families.
\begin{enumerate}
\item If \(G\) is abelian, then \(G=C_n\), \(m=n-1\), \(\delta=n\), and \(q=n+1=p^a\ge3\) is a prime power. In this case \(N=n(n+1)\).
\item If \(G\) is nonabelian, then \(G\) is an extraspecial \(2\)-group of order \(n=2s^2\), where \(s\ge2\) is a power of \(2\). Moreover \(m=s\), \(\delta=2s\), and \(N=6s^2\).
\end{enumerate}
\end{lemma}
\begin{proof}
For abelian \(G\), the inequality \(0<m<n\) and the theorem of Nikshych and Ostrik \cite[Theorem~A.14]{Ostrik} give \(m=n-1\) and \(G=C_n\). Equation~\eqref{eq:N} gives \(\delta=n\), so \cite[Corollary~7.4]{EGO} applies. For nonabelian \(G\), integrality makes \(\D\) weakly group-theoretical by \cite[Theorem~A.11]{Ostrik}. It consequently admits a unitary realization by \cite[Theorem~5.20]{GHR}. Izumi's classification of unitary near-group categories with nonabelian group of invertibles gives the second assertion \cite[Theorem~6.1]{Izumi}.
\end{proof}

We work with a pseudo-unitary Galois conjugate of \(\C\), which exists by \cite[Lemma~4.1]{DS} and has the same based ring. We use its positive spherical structure and the induced one on its center. Thus \(\dim\) agrees with \(\FPdim\) in both categories. Let \(F:\ZC\to\C\) be the forgetful functor and \(I\) its right adjoint.

The ring \(K_0(\C)\) has a linear character \(\chi_-\) which restricts to \(\FPdim\) on \(K_0(\D)\) and sends \(\rho\) to \(d_-=\kappa-d=-N/d\). The remaining irreducible representations, apart from \(\FPdim\), are obtained by extending each irreducible representation \(\phi\ne\FPdim\) of \(K_0(\D)\otimes_{\ZZ}\CC\) by zero on \(\rho\) \cite[Propositions~3.3--3.5]{DS}. Write \(A\) and \(B_\phi\) for the simple objects of \(\ZC\) corresponding respectively to \(\chi_-\) and to these extensions under \cite[Theorem~2.13]{Ostrik}. Then
\begin{align}
 I(\one)&=\one\oplus A\oplus\bigoplus_{\phi\ne\FPdim}(\dim\phi)B_\phi, \label{eq:ind}\\
 h:=\dim A&=\frac{d^2}{N}=1+\frac{\kappa}{N}d,\qquad
 \dim B_\phi=\frac{\Delta}{f_\phi}. \label{eq:h}
\end{align}
Here \(f_\phi\) denotes the formal codegree of \(\phi\), which is unchanged by extension. Indeed \(f_{\chi_-}=N+d_-^2\), so \(\Delta/f_{\chi_-}=d^2/N\). By adjunction, \(F(A)\) contains the unit once and \(F(B_\phi)\) contains it \(\dim\phi\) times. All summands of \(I(\one)\) have trivial twist \cite[Theorem~2.5]{Ostrik}.

The representations \(\phi\) in \eqref{eq:ind} consist of the linear character \(\eta\) with \(\eta(g)=1\), \(\eta(t)=m-\delta\), and the nontrivial irreducible representations \(\pi\) of \(G\), extended by zero on \(t\). Their formal codegrees are \cite[Lemma~A.4]{Ostrik}
\begin{equation}\label{eq:f}
 f_\eta=n+(\delta-m)^2,\qquad f_\pi=n/\dim\pi .
\end{equation}
In particular \(f_\phi\le N\), so \(\dim B_\phi\ge\Delta/N=1+h\). We shall also use \(FI(\one)=\sum_{U\in\Irr(\C)}UU^*\) \cite[Proposition~2.4]{Ostrik}. Substitution gives
\begin{equation}\label{eq:FI}
 FI(\one)=(n+2)\one+2\sum_{g\ne1}g+(m+\delta)t+\kappa\rho .
\end{equation}

\begin{lemma}\label{lem:parts}
If \(d\) is irrational, then
\begin{equation}\label{eq:parts}
 F(A)=\one+\frac{\kappa}{N}\rho,\qquad
 \sum_{U\in\Irr(\D)}[F(B_\phi):U]\dim U=\frac{2N}{f_\phi}.
\end{equation}
If \(d\) is an integer, then \(F(A)\in\D\) and \(h\) is an integer greater than one.
\end{lemma}
\begin{proof}
As in \cite[Lemmas~4.2 and~4.3]{DS}, we compare dimensions after forgetting to \(\C\). When \(d\) is irrational, the coefficient of \(1\) in the expansion of \(\dim F(W)\) in the basis \(1,d\) of \(\mathbb Q(d)\) is the total dimension of its summands in \(\D\). Apply this to \eqref{eq:h}, using \(\Delta=2N+\kappa d\) and \([F(A):\one]=1\). When \(d\) is integral, \(d(d-\kappa)=N\) gives \(d\le N\) and \(h\le d\). Since \(F(A)\) contains \(\one\) and has dimension at most \(d\), it cannot also contain \(\rho\). Hence \(h\) is integral. Neither \(n(n+1)\) nor \(6s^2\) is a square. Thus \(d^2=N\) is impossible, and \eqref{eq:h} yields \(h>1\).
\end{proof}

\section{A permutation representation in the integral case}\label{sec:perm}

Assume throughout this section that \(d\in\ZZ\). We adapt the permutation representation argument of \cite[Sec.~4]{DPW} to a near-group subcategory of positive multiplicity. Write \(S\) for the unnormalized \(S\)-matrix of \(\ZC\). If \(A_\psi\) is the summand of \(I(\one)\) corresponding to a linear character \(\psi\), then for every simple \(W\in\ZC\)
\begin{equation}\label{eq:centralchar}
 S_{A_\psi,W}/\dim A_\psi=\psi(F(W)).
\end{equation}
This is the character of \(K_0(\ZC)\) induced by the forgetful homomorphism on the representation \(\psi\) \cite[Example~2.9 and Theorem~2.13]{Ostrik}.

\begin{proposition}\label{prop:perm}
Let \(\T=\langle A\rangle\subset\ZC\), and let \(\PP\) be the fusion subcategory of \(\C\) generated by \(F(A)\). There are a finite group \(K\), a subgroup \(H\le K\), and tensor equivalences under which
\[
 \T\simeq\Rep(K),\qquad \PP\simeq\Rep(H),\qquad
 F|_{\T}\simeq\operatorname{Res}^K_H.
\]
The equivalence for \(\T\) is symmetric. The group \(K\) acts faithfully and doubly transitively on a set \(\Omega\) of size \(1+h\), with permutation representation \(\one\oplus A\). The subgroup \(H\) fixes a point and acts transitively on the remaining \(h\) points. If \(\PP\) is pointed, then \(h=|H|\) divides \(n\).
\end{proposition}
\begin{proof}
Lemma~\ref{lem:parts} gives \(F(A)\in\D\), where \(\chi_-\) agrees with \(\dim\). Equation~\eqref{eq:centralchar} gives \(S_{A,A}=h^2\). On each simple summand of \(A\otimes A\) the double braiding is scalar, with eigenvalue a root of unity by balancing. Since the categorical dimensions are positive, this equality of traces makes every eigenvalue one. Hence \(A\) centralizes itself and \(\T\) is symmetric. As \(\theta_A=1\), balancing and duality give trivial twist on \(\T\). A symmetric fusion category with its positive spherical structure and trivial twist is Tannakian \cite[Sec.~9.9]{EGNO}. Write it as \(\Rep(K)\). The representation \(A\) is faithful because it tensor generates \(\T\).

The restriction \(F:\T\to\PP\) is dominant by construction, and restricting the half-braidings to objects of \(\PP\) gives it a central structure. If \(R\) is its right adjoint, then \(R(\one)\) is a connected \'etale algebra in \(\Rep(K)\), and \(\PP\) is tensor equivalent to its category of modules \cite[Lemma~3.5]{DMNO}. Such an algebra is the function algebra of a transitive \(K\)-set \(K/H\). Taking the fiber of an equivariant module at \(H\) identifies its module category with \(\Rep(H)\) and the free-module functor with restriction. In particular,
\begin{equation}\label{eq:index}
 [K:H]=\dim R(\one).
\end{equation}

The subcategory \(\D\subset\C\) corresponds to a connected \'etale subalgebra \(L\subset I(\one)\) with \(\dim L=\Delta/N=1+h\) \cite[Theorem~4.10]{DMNO}. It contains the unit once. Each \(B_\phi\) already has dimension at least \(1+h\), so \eqref{eq:ind} forces \(L=\one\oplus A\) as an object. Thus \(L\) is an algebra in \(\T\), of the form \(\Fun(\Omega)\) for a transitive \(K\)-set \(\Omega\). The action is faithful, and \(\dim\End_K(\CC[\Omega])=2\) implies that \(K\) has just two orbits on \(\Omega\times\Omega\). This gives double transitivity.

The inclusion \(L\hookrightarrow I(\one)\) followed, after forgetting, by the counit \(FI(\one)\to\one\) gives an \(H\)-equivariant unital algebra map \(\Fun(\Omega)\to\CC\). Here the counit is an algebra map for the canonical algebra structure on \(I(\one)\). Evaluation at a point of \(\Omega\) is \(H\)-equivariant precisely when that point is fixed. Also \(\dim\Fun(\Omega)^H=[F(L):\one]=2\), so the remaining points form a single orbit. If \(\PP\) is pointed, \(H\) is abelian. Its action on that orbit is faithful and transitive, hence regular. It follows that \(h=|H|=\FPdim(\PP)\) divides \(n\), since \(G(\PP)\le G(\D)\).
\end{proof}

\section{The cyclic case}\label{sec:cyclic}

We first record a bound that applies to any invertible object of finite order. We use the positive spherical structure throughout.

\begin{lemma}\label{lem:indicator}
Let \(x\) be an invertible object of order \(r\) in a pseudo-unitary fusion category \(\mathcal B\). Let \(F_{\mathcal B}:\mathcal Z(\mathcal B)\to\mathcal B\) be the forgetful functor. Then
\[
 \sum_{\substack{Z\in\Irr(\mathcal Z(\mathcal B))\\ \theta_Z=1}}
    [F_{\mathcal B}(Z):x]\dim Z
 \ \le\ \frac{\dim\mathcal B}{r}.
\]
\end{lemma}
\begin{proof}
Write \(w_Z=[F_{\mathcal B}(Z):x]\dim Z\). The induction of \(x\) has dimension \(\dim\mathcal B\), so \(\sum_Z w_Z=\dim\mathcal B\). For \(1\le j<r\) the space \(\Hom(\one,x^{\otimes j})\) vanishes, and hence the \(j\)th Frobenius--Schur indicator \(\nu_j(x)\) is zero. The center formula of Ng and Schauenburg \cite[Theorem~4.1]{NS} gives \(\sum_Z w_Z\theta_Z^j=(\dim\mathcal B)\nu_j(x)=0\). The sums with exponent \(-j\) vanish by complex conjugation. For \(|z|=1\), put \(P_r(z)=|1+z+\cdots+z^{r-1}|^2\). Its constant Laurent coefficient is \(r\) and its nonconstant exponents lie between \(1-r\) and \(r-1\). Thus
\[
 r^2\sum_{\theta_Z=1} w_Z\ \le\ \sum_Z w_Z P_r(\theta_Z)
      =r\dim\mathcal B,
\]
as required.
\end{proof}

Now take \(G=C_n\) as in Lemma~\ref{lem:types}, and fix a generator \(x\). Write \(B=B_\eta\) and \(C_\lambda=B_\lambda\) for the \(n-1\) nontrivial characters \(\lambda\) of \(G\). Every summand in \eqref{eq:ind} occurs once. By \eqref{eq:f},
\begin{equation}\label{eq:cycdims}
 \dim B=\frac{\Delta}{n+1}=n(1+h),\qquad
 \dim C_\lambda=\frac{\Delta}{n}=(n+1)(1+h).
\end{equation}

\begin{lemma}\label{lem:generator}
The object \(F(A)\) contains \(x\). In particular \(d\in\ZZ\).
\end{lemma}
\begin{proof}
By \eqref{eq:FI}, \([FI(\one):x]=2\). If \([F(A):x]=0\), the two copies must both come from \(B\) and the \(C_\lambda\). These simples have trivial twist. By \eqref{eq:cycdims} their contribution to the sum in Lemma~\ref{lem:indicator} is at least \(2\Delta/(n+1)>\Delta/n\). This proves the first assertion. The irrational case of Lemma~\ref{lem:parts} would give \([F(A):x]=0\). As \(d\) is an algebraic integer of degree at most two, the second assertion follows.
\end{proof}

Use \(\T,\PP,K,H,\Omega\) and \(R\) as in Proposition~\ref{prop:perm} and its proof. Since \(x\) generates \(G\) and belongs to \(\PP\), we have either \(\PP=\D\) or \(\PP=\C_{\rm pt}\), the subcategory of invertibles and their direct sums. The first case occurs precisely when \(t\) is a summand of \(F(A)\).

\begin{lemma}\label{lem:stab}
The subgroup \(H\) is the full stabilizer of a point of \(\Omega\). If \(J\le H\) is the stabilizer of a second point, then \(J\le\ker x\), where \(x\) is regarded as a linear character of \(H\).
\end{lemma}
\begin{proof}
For every nontrivial \(\lambda\in\widehat G\) one has \(\lambda(x)\ne1\). On every simple \(U\in\D\), \(\operatorname{Re}\lambda(U)\le\dim U\), with strict inequality at \(x\). Thus \(\operatorname{Re}\lambda(F(A))<h\). By \eqref{eq:centralchar} and symmetry of \(S\), \(C_\lambda\) does not centralize \(A\), so \(C_\lambda\notin\T\). If \(t\) occurs in \(F(A)\), the same reasoning with \(\eta\) gives \(B\notin\T\), since \(\eta(t)=-1<n\).

Suppose \(\PP=\C_{\rm pt}\). Then \(|H|=n\). If \(B\) belonged to \(\T\), we would have \(R(\one)=\one\oplus A\oplus B\). Indeed each simple of \(\T\) occurs in \(R(\one)\) with its multiplicity in \(I(\one)\), by adjunction for the two forgetful functors. Equations~\eqref{eq:index} and \eqref{eq:cycdims} would give
\[
 |K|=n(n+1)(1+h)<n^2(1+h)^2=(\dim B)^2,
\]
contrary to \(B\) being an irreducible representation of \(K\). Hence in both cases \(R(\one)=\one\oplus A\), and \([K:H]=1+h=|\Omega|\). Since \(H\) fixes a point, it is its full stabilizer.

The restriction of \(\CC[\Omega]=\one\oplus A\) to \(H\) is the direct sum of the fixed-point representation and \(\CC[H/J]\). Consequently \(F(A)\simeq\CC[H/J]\). By Lemma~\ref{lem:generator} and Frobenius reciprocity, \(x|_J\) is trivial.
\end{proof}

\subsection{The full near-group image}
Assume \(\PP=\D\). Then \(|H|=n(n+1)\), and \(H\) has an irreducible representation of degree \(n\). By \cite[Proposition~2.1]{Snyder}, \(H=V\rtimes B_0\), where \(V\) is elementary abelian of order \(q=n+1=p^a\), and \(B_0\) has order \(n\) and acts freely and transitively on \(V\setminus\{1\}\). The character \(x\) has order \(n\), so \(\ker x\) has order \(q\) and contains \(V\). Thus \(\ker x=V\), \(B_0\simeq C_n\), and Lemma~\ref{lem:stab} gives \(J\le V\).

We claim \(B_0\cap kB_0k^{-1}=1\) for all \(k\in K\setminus B_0\). For \(k\in H\setminus B_0\) this follows from the free action of \(B_0\) on \(V\setminus\{1\}\). For \(k\notin H\), the intersection \(H\cap kHk^{-1}\) is the stabilizer of two distinct points of \(\Omega\). It is conjugate in \(H\) to \(J\) by transitivity on the other points. It is therefore a \(p\)-group and intersects \(B_0\) trivially.

The Frobenius theorem applied to the action on \(K/B_0\) gives \(K=M\rtimes B_0\) with Frobenius kernel \(M\). This kernel is nilpotent by Thompson's theorem \cite{Thompson}. In the faithful, doubly transitive action on \(\Omega\), the nontrivial normal subgroup \(Z(M)\) is transitive, since its orbits form a system of imprimitivity. Hence \(Z(M)\) is regular. A regular abelian subgroup of a symmetric group is its own centralizer, since a commuting permutation is determined by the image of one point. Thus \(M=Z(M)\) acts regularly on \(\Omega\), and \(M\cap H=1\). But \(K/M\) has order \(n\), prime to \(p\), so \(1\ne V\le M\cap H\). This contradiction excludes \(\PP=\D\).

\subsection{The pointed image}
The following bound will be used for the universal grading of a de-equivariantization. Here \(\Vect_V^\omega\) denotes the category of \(V\)-graded vector spaces with associator given by the \(3\)-cocycle \(\omega\).

\begin{lemma}\label{lem:orth}
Let a fusion category be faithfully graded by a finite group \(U\), with neutral component \(\Vect_V^\omega\), where \(V\) is elementary abelian of order \(q=p^a>1\). If every nonneutral component has rank one, then
\[
 |U|\le 1+q/p.
\]
\end{lemma}
\begin{proof}
Assume \(U\ne1\). A rank-one component is equivalent to \(\Vect\) as a linear category. Its left module structure gives a tensor functor \(\Vect_V^\omega\to\End_{\CC}(\Vect)\simeq\Vect\), where the target consists of linear endofunctors under composition. On the invertible simples the tensor structure is a \(2\)-cochain trivializing \(\omega\). Thus we may use \(\Vect_V\) as the neutral component.

The components are invertible bimodule categories, and their products give a homomorphism
\[
 U\longrightarrow\BrPic(\Vect_V)\simeq O(V\oplus\widehat V,Q),
 \qquad Q(v,\lambda)=\lambda(v),
\]
by \cite[Theorem~6.1 and Corollary~1.2]{ENO}. Denote the image of \(u\) by \(\gamma_u\). Put \(L=\{1\}\oplus\widehat V\) and \(L_u=\gamma_u(L)\). By \cite[Proposition~10.8]{ENO}, the rank of the \(u\)-component is \(|L\cap L_u|\). For \(u\ne w\), it follows from the rank of the \(u^{-1}w\)-component that \(L_u\cap L_w=\{1\}\). The subgroups \(L_u\) thus account for \(|U|(q-1)\) distinct nonidentity elements on which \(Q=1\).

There are \(q-1\) such elements of the form \((1,\lambda)\). For each \(v\ne1\), exactly \(q/p\) characters annihilate \(v\). The total is \((q-1)(1+q/p)\), proving the bound.
\end{proof}

Return to \(\PP=\C_{\rm pt}\). The character group of the abelian group \(H\) is \(G=C_n\), so \(H\) is cyclic of order \(n\). Proposition~\ref{prop:perm} gives \(h=n\) and shows that \(H\) acts regularly on the other \(n\) points of \(\Omega\). By Lemma~\ref{lem:stab}, \(K\) is a Frobenius group with complement \(H\) in this action. The quotient by its Frobenius kernel gives a retraction \(K\to H\). Inflation along this retraction defines a Tannakian subcategory \(\Rep(H)\subset\T\subset\ZC\) on which \(F\) restricts to an equivalence onto \(\C_{\rm pt}\). Indeed, restriction back to the complement is the identity on \(\Rep(H)\).

Consequently \(\C\simeq\E^H\) for the de-equivariantization \(\E\) by this central copy of \(\Rep(H)\) \cite[Theorem~8.23.3]{EGNO}. Recall that simple objects of an equivariantization are indexed by an orbit on \(\Irr(\E)\) and an irreducible projective representation of its stabilizer \cite[Sec.~2]{BN}. For a stabilizer \(S_0\le H\), its factor set is a coboundary since \(S_0\) is cyclic. After a trivialization the simples over the orbit are indexed by \(\widehat{S_0}\). Tensoring with \(\chi\in\widehat H\) multiplies the index by \(\chi|_{S_0}\). As restriction \(\widehat H\to\widehat{S_0}\) is surjective, a simple fixed by all these characters must have \(S_0=1\).

The simples above the unit of \(\E\) account for all \(n\) invertibles of \(\C\). Both \(t\) and \(\rho\) are fixed by them and hence lie above distinct free orbits, each of size \(n\). Their images in \(\E\) are the respective orbit sums. The simples in the first orbit have dimension \(\delta/n=1\), and those in the second have dimension \(d/n=\sqrt q\) by \(d^2=Nh=n^2q\). Thus \(V=G(\E)\) has order \(q\) and the remaining \(q-1\) simples all have dimension \(\sqrt q\). The action of \(H\) on \(V\) is transitive on \(V\setminus\{1\}\). Since \(V\) is a \(p\)-group, its nontrivial characteristic center contains this entire orbit, and every element in the orbit has order \(p\). Hence \(V\) is elementary abelian.

Left multiplication by \(V\) permutes the \(q-1\) noninvertible simples. Counting its orbits modulo \(p\) gives a common fixed point. The group \(H\) preserves \(V\) and acts transitively on the noninvertible simples, so every one of them is fixed by \(V\). For each such \(Y\), rigidity gives \([YY^*:v]=1\) for every \(v\in V\). These constituents account for the entire dimension of \(YY^*\). It follows that
\[
 YY^*=\sum_{v\in V}v,\qquad \E_{\rm ad}=\E_{\rm pt}\simeq\Vect_V^\omega
\]
for some \(\omega\). Since \(\FPdim(\E)=q+(q-1)q=q^2\), the universal grading group of \(\E\) has order \(q\). Each nonneutral component has dimension \(q\) and thus contains exactly one simple object. Lemma~\ref{lem:orth} gives \(q\le1+q/p\), which is impossible for \(q\ge3\). This completes the cyclic case.

\section{The extraspecial case}\label{sec:extra}

\begin{proposition}\label{prop:extra}
The nonabelian case of Lemma~\ref{lem:types} cannot occur.
\end{proposition}
\begin{proof}
Let \(n=2s^2\), \(m=s\), \(\delta=2s\), and \(N=6s^2\), where \(s\ge2\) is a power of two. First suppose \(d\) is an integer. The subcategory \(\PP\subseteq\D\) from Proposition~\ref{prop:perm} is tensor equivalent to a representation category, so its Grothendieck ring is commutative. It is proper in \(\D\), since \(K_0(\D)\) contains the noncommutative group ring \(\ZZ G\). Every proper fusion subcategory of \(\D\) is pointed, since \(t^2\) contains every invertible. Hence \(h\mid 2s^2\) by Proposition~\ref{prop:perm}. Now \(d^2=6s^2 h\) has \(3\)-adic valuation one, a contradiction.

Suppose \(d\) is irrational. Write \(Z(G)=[G,G]=\{1,z\}\). Every noncentral conjugacy class is \(\{g,gz\}\), since the commutators with a noncentral element exhaust \(\{1,z\}\). Thus \(G\) has \(s^2+1\) conjugacy classes and \(s^2\) linear characters. It has exactly one nonlinear irreducible representation \(\pi\), of degree \(s\) by the sum of squares of degrees.

For a central simple \(W\), set \(D(W)=\sum_{U\in\Irr(\D)}[F(W):U]\dim U\). Equations \eqref{eq:f} and \eqref{eq:parts} give the following data. The second column counts representations of the indicated type. The third is also the multiplicity of \(\one\) in \(F(B_\phi)\).
\[
\begin{array}{lcccc}
\toprule
\phi & \text{number} & [I(\one):B_\phi] & f_\phi & D(B_\phi)\\
\midrule
\eta &1&1&3s^2&4\\
\lambda\in\widehat G,\ \lambda\ne1 &s^2-1&1&2s^2&6\\
\pi &1&s&2s&6s\\
\bottomrule
\end{array}
\]
By \eqref{eq:FI}, \(FI(\one)\) contains \(3s\) copies of \(t\). Neither \(\one\) nor \(F(A)\) contributes any. If \(s\ge4\), then \(\dim t=2s\ge8\), so the first two rows cannot contribute. The multiplicity \(s\) of \(B_\pi\) therefore forces three copies of \(t\) in \(F(B_\pi)\). They use its entire \(\D\)-dimension \(6s\), although \(F(B_\pi)\) also contains \(s\) copies of the unit.

It remains to consider \(s=2\), for which \(\dim t=4\). The unit in \(F(B_\eta)\) leaves only three dimensions, so \(t\) does not occur there. Each of the three objects \(F(B_\lambda)\) contains at most one \(t\), and \(F(B_\pi)\), which contains the unit twice, contains at most two. Since \(B_\pi\) has multiplicity two in \(I(\one)\), the required six copies force \([F(B_\pi):t]=2\), and exactly two of the three \(F(B_\lambda)\) contain \(t\). For each of these two, the part of \(F(B_\lambda)\) in \(\D\) is \(\one+t+v\) with \(v\in G\setminus\{1\}\).

For any \(W\in\ZC\), conjugation by \(G\) preserves \(F(W)\), so the multiplicities of its invertible constituents are constant on conjugacy classes. The single nontrivial invertible \(v\) in each of these two objects must therefore equal \(z\). This exhausts the two copies of \(z\) in \eqref{eq:FI}. On the other hand, the part of \(F(B_\eta)\) in \(\D\) consists of the unit and three nontrivial invertibles, counted with multiplicity. These three must come from noncentral conjugacy classes, all of size two. This is impossible.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Under \(m>0\), Lemma~\ref{lem:types} gives precisely the alternatives excluded in Section~\ref{sec:cyclic} and Proposition~\ref{prop:extra}. Therefore \(m=0\).
\end{proof}

\end{document}